\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered,pdfencoding=auto]{hyperref}
\newcommand{\Authors}{Bi Lun, Bohan Zhao, Weidi Zhao}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PP}{\mathbb{P}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\front}[3]{%

\pagestyle{myheadings}\markright{\small\itshape #2}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries #3\par}
\vskip 12pt
{\large Bi Lun\qquad Bohan Zhao\qquad Weidi Zhao}
\end{center}}
\hypersetup{pdftitle={Geometric progressions on quadratic twists of a fixed hyperelliptic curve},pdfauthor={\Authors},pdfsubject={Number theory}}
\begin{document}
\front{Geometric progressions on quadratic twists of a fixed hyperelliptic curve}
{Geometric progressions on quadratic twists}
{Geometric progressions on quadratic twists\\[3pt]of a fixed hyperelliptic curve}

\begin{abstract}
For every genus $g\ge2$ we exhibit a single split hyperelliptic curve
with infinitely many positive squarefree twists carrying two integral
points in different geometric orbits. Infinitely many twists of each sign
carry three rational points in different orbits. Their abscissae are in
geometric progression with the same prescribed even nonsquare ratio.
This gives counterexamples in every such genus to both finiteness
predictions in Granville's Conjecture 2. An intersection of two conic
conditions has genus one and positive rank. A third condition raises the
genus to five, giving finiteness for progressions of length four.
\end{abstract}

\section{One polynomial for both orbit problems}

For a separable $f\in\Z[X]$ let $C_d$ denote the smooth projective model of
$d y^2=f(x)$, where $d$ is a nonzero signed squarefree integer. We count
affine points with $y\ne0$, with integrality referring to both coordinates
of this equation. Two points on the same twist are identified if an
automorphism over $\overline{\Q}$ takes one to the other.

Granville \cite[Conjecture 2]{G} predicts that, once the genus is
sufficiently large, for each fixed model only finitely many twists
have more than one integral orbit, and only finitely many have more
than two rational orbits. We construct both phenomena for one polynomial
in each genus. Taking the full geometric group makes the orbit
separation apply also to any smaller group of allowed automorphisms.

Fix an even integer $q\ge2$ which is not a square. For $g\ge2$ set
\[
 n=2g+1,\qquad c=q^{n-1},\qquad M=q^n-1,\qquad
 f(X)=\prod_{j=0}^{n-1}(X-q^j).
\]
A progression of length $m$ consists of nonbranch points on a common
twist with abscissae $x,qx,\ldots,q^{m-1}x$ for some $x\ne0$.

\begin{theorem}\label{main}
For the polynomial above the following assertions hold.
\begin{enumerate}
\item Infinitely many positive squarefree $d$ admit an integral progression
of length two.
\item For each sign there are infinitely many squarefree $d$ of that
sign admitting a rational progression of length three.
\item Only finitely many $d$ admit a rational progression of length four.
Only finitely many admit a rational progression of length three whose
first abscissa is integral.
\end{enumerate}
All terms of each progression belong to distinct geometric orbits.
\end{theorem}

The first two parts concern the same $f$ and need not use the same twists.
The last part concerns this prescribed ratio. It imposes no bound on the
number of unrelated points on a twist.

For $q=2$ the polynomial and the conic relating $x$ and $2x$ occur
in the second example of \cite[Sec.~7]{G}, credited there to the referee.
Here odd degree makes a Pell specialization possible. The extra
condition for a triple leads to an elliptic curve for which we give a
uniform point of infinite order. Related constructions for twists and
for varying hyperelliptic models occur in \cite[Sec.~8]{Pe} and \cite{AS}.

\section{Separation of the orbits}

\begin{lemma}\label{orbits}
The stabilizer of $B=\{1,q,\ldots,c,\infty\}$ in
$\operatorname{PGL}_2(\mathbb C)$ is trivial. Nonbranch points of
$C_d$ are geometrically equivalent exactly when their abscissae agree.
\end{lemma}
\begin{proof}
A projectivity preserving $B$ is real, since its values at three real
points are real. It acts by a rotation or reflection on the cyclically
ordered set $B\subset\PP^1(\R)$. Label each consecutive window
$(a,b,c',d')$ by
\[
 \frac{(c'-a)(d'-b)}{(b-a)(d'-c')}.
\]
This cross ratio is unchanged by reversal, and we use limits at infinity.
Four successive finite powers give $(q+1)^2/q$. The four windows
containing infinity, beginning with the one ending there, give
\[
 q+1,\qquad \frac{c-1}{c-c/q},\qquad \frac{c-1}{q-1},\qquad 1+1/q.
\]
The second is strictly between $1+1/q$ and $2$, and the third is at
least $1+q+q^2+q^3$. Thus the four labels are distinct and each occurs
only once. All four windows must be fixed as unoriented windows.
A nonidentity rotation fixes none, and a reflection fixes at most two.

The degree-two function $x$ is unique up to projective change. Indeed,
two distinct degree-two rational subfields generate the entire function
field, giving a birational image of bidegree $(2,2)$ in
$\PP^1\times\PP^1$ and hence geometric genus at most one. Every
automorphism therefore descends to a projectivity preserving $B$.
The involution $y\mapsto-y$ exchanges the two points above each
nonbranch abscissa.
\end{proof}

\section{Pairs from a Pell equation}

Cancellation of consecutive factors gives
\begin{equation}\label{ratio}
 \frac{f(qx)}{f(x)}=q^{2g} R(x),\qquad
 R(x)=\frac{qx-1}{x-c}.
\end{equation}
Choose positive integers $r,s$ with $r^2-qs^2=1$ and set $x=c+Ms^2$.
Then $qx-1=M r^2$, so $R(x)=(r/s)^2$. The positive integers
$f(x)$ and $f(qx)$ have the same squarefree part $d$, giving two
integral points on $C_d$. The Pell equation has solutions with $s$
unbounded. Faltings' theorem \cite{F} gives only finitely many rational
points on any fixed $C_d$, so these pairs use infinitely many twists.
Lemma~\ref{orbits} separates their orbits.

\section{A genus-one parameter curve for triples}

Let $Y$ be the smooth projective curve defined by
\begin{equation}\label{Y}
 u^2=R(x),\qquad v^2=R(qx).
\end{equation}
Away from the finitely many exceptional abscissae, \eqref{ratio} identifies
the rational solutions with the two square conditions for a triple.
The two branch pairs $\{q^{-1},c\}$ and $\{q^{-2},c/q\}$ are disjoint.
Their square classes are independent over $\overline{\Q}(x)$, so $Y$
is geometrically connected of degree four over the line.
Riemann--Hurwitz gives $2g(Y)-2=-8+4\cdot2=0$. Use
$O=(0,q^{-g},q^{-g})$ as origin.

\begin{proposition}\label{positive}
The group $Y(\Q)$ has positive rank. There are infinitely many
rational abscissae on $Y$ in each of $x>c$ and $x<q^{-2}$.
\end{proposition}
\begin{proof}
Put $z=q^2x$ and $W=uv(z-q^n)(z-q^{n+1})/q$. Substitution gives
\[
 W^2=(z-1)(z-q)(z-q^n)(z-q^{n+1}).
\]
Write $A=q-1$, $B_0=q^n-1$, $C=q^{n+1}-1$, $K=AB_0C$.
The simultaneous change of signs of $u,v$ fixes $W$, and taking the
quotient gives the degree-two map $\pi$ to
\[
 E:\quad Z^2=(X+B_0C)(X+AC)(X+AB_0),\qquad
 X=\frac{K}{1-z},\quad Z=\frac{KW}{(1-z)^2}.
\]
The roots are distinct. We have $\pi(O)=P=(K,Kq^{n+1})$.
Changing the sign of $u$ at $O$ gives a point $O'$ with image $-P$.
The tangent slope at $P$ is
\[
 \lambda=\frac{Aq^n+B_0q+C}{2}
        =\frac{3q^{n+1}-q^n-q-1}{2}.
\]
Since $q$ is even, $X(2P)=\lambda^2-2K-a_2$, with
$a_2=B_0C+AC+AB_0$, has reduced denominator four. The substitution
$X'=9X+3a_2$, $Z'=27Z$ gives a short integral Weierstrass model and
preserves this denominator. By Nagell--Lutz \cite{NL}, $2P$ has infinite
order. The morphism $\pi-P$ sends the origin to the origin and hence
is a homomorphism. It takes $O'$ to $-2P$.

The simultaneous inequalities $R(x),R(qx)\ge0$ give the closed arc
from $q^{-2}$ through infinity to $c$, including the points of the
smooth model over the endpoints. Its interior has four real sheets.
At $q^{-2}$ the two choices for $v$ coalesce, and at $c$ the two
choices for $u$ coalesce in the coordinate $1/u$. There is no branching
at infinity. These identifications make $Y(\R)$ a single circle.
The multiples of $O'$ are dense in it. Each interval in the statement
lifts to nonempty open arcs, and $x$ has finite fibres.
\end{proof}

If $x>c$, the three values of $f$ are positive. If $x<q^{-2}$, all
three are negative since $n$ is odd. Drop $x=0$ and the finitely many
exceptional values. Each nonzero rational square class has a unique
signed squarefree integer representative. Proposition~\ref{positive}
and Faltings' theorem applied to each twist now give the second assertion
of Theorem~\ref{main}.

\section{The length bound}

For a progression of length four adjoin the three square roots of
$R(q^j x)$, $0\le j\le2$. The six branch points
$q^{-1-j},q^{n-1-j}$ are distinct since $n\ge5$. The cover is
geometrically connected of degree eight, and the inertia order at each
branch point is two. The genus $g_4$ satisfies
\[
 2g_4-2=-16+6\cdot4=8.
\]
Faltings' theorem gives finiteness of rational starting abscissae, and
each determines its twist. For triples, $x$ is a nonconstant function
on $Y$ of genus one. Siegel's theorem \cite{S} implies that $x$ takes
integral values at only finitely many rational points. Indeed the
inverse image of the affine line under $x$ is finite over that line.
Generators of its coordinate ring integral over $\Q[x]$ have uniformly
bounded denominators at integral $x$, by clearing the fixed denominators
in their monic equations. Thus Siegel applies after inverting finitely
many fixed primes. This proves the remaining assertions of
Theorem~\ref{main}.

\section{Two examples in genus two}

Take $q=2$, $g=2$, so $f(X)=(X-1)(X-2)(X-4)(X-8)(X-16)$.
The Pell solution $(r,s)=(3,2)$ gives the points $(140,48)$ and
$(280,288)$ on the twist
$d=18\,533\,009=11\cdot17\cdot23\cdot31\cdot139$.
For $d=262\,026\,695=5\cdot7\cdot17\cdot23\cdot41\cdot467$ a triple is
\[
 (x_i,y_i)=\left(\frac{2^i\cdot1408}{7},\frac{b_i}{343}\right)
 \quad(0\le i\le2),\qquad
 (b_0,b_1,b_2)=(11232,66144,381600).
\]
Both examples follow by direct substitution. Lemma~\ref{orbits}
separates the orbits without a computational test.

\paragraph{Preparation.}
OpenAI Codex assisted with restructuring the proof, checking the
displayed examples and preparing the English manuscript.

\pdfbookmark[1]{References}{papers-references}

\end{document}